\documentclass[10pt,leqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=26mm,headheight=14pt,headsep=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array,graphicx,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{microtype}
\definecolor{Blue}{HTML}{245488}
\definecolor{Teal}{HTML}{00766D}
\definecolor{Ochre}{HTML}{B54A27}
\definecolor{Ink}{HTML}{26394D}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Eren Ercan}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[1]

\newcommand{\credit}{\author{Eren Ercan}\email{eren321@gmail.com}\date{28 December 2026}}
\newcommand{\opening}{\maketitle\tableofcontents\medskip}
\newenvironment{results}{\par\begingroup\small\noindent\begin{tabular*}{\linewidth}{@{}p{.225\linewidth}@{\extracolsep{\fill}}p{.65\linewidth}r@{}}\toprule Setting & Conclusion & Result\\\midrule}{\bottomrule\end{tabular*}\par\endgroup\medskip}
\tikzset{>=Latex,every node/.style={font=\small},dot/.style={circle,fill=Ink,inner sep=1.9pt}}

\title[Boundary rigidity of $\mathrm{CAT}(0)$ disks]{Boundary rigidity and stability of $\mathrm{CAT}(0)$ disks}
\hypersetup{pdftitle={Boundary rigidity and stability of CAT(0) disks}}
\credit
\newcommand{\cat}{\mathrm{CAT}(0)}
\newcommand{\area}{\operatorname{area}}

\newcommand{\crs}{\mathcal C}
\newcommand{\ch}{\mathcal G}
\hypersetup{pdftitle={Boundary rigidity and stability of CAT(0) disks},pdfauthor={Eren Ercan}}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\begin{document}
\begin{abstract}
A compact $\cat$ disk with rectifiable boundary is determined by the distances between its boundary points. If a boundary homeomorphism changes these distances by at most $\delta$ and the perimeters are at most $L$, it extends to a correspondence of distortion at most $C L^{14/15}\delta^{1/15}$ for an absolute constant $C$. If the boundary distances increase, area increases, strictly unless the given map extends isometrically. The proof recovers positions along chords by sorting their crossings into narrow angular intervals. It permits flat regions, branching of geodesics and nonconvex boundaries.
\end{abstract}
\opening
\begin{results}
Boundary distances & A uniform power estimate for the whole disk & \ref{main}\\
Comparison & Strict area comparison and a formula for the difference & \ref{area}\\
Angles & An integral bound from errors in distances & \ref{angles}\\
Positions & Recovery of the order along a chord up to small error & \ref{transfer}\\
Approximation & Smooth disks with control of boundary and area & \ref{approx}\\
\end{results}

\section{Distances measured through a disk}
A $\cat$ disk is a compact geodesic metric space homeomorphic to a closed disk in which distances across a geodesic triangle are at most the corresponding Euclidean comparison distances. Its boundary is the topological boundary circle. We assume this circle is rectifiable. Given a boundary homeomorphism between two such disks $X_1,X_2$, write $S$ for the identified circle and $d_i$ for the two distances, including their restrictions to $S$. All distances are measured through the disks.

A correspondence is a subset of $X_1\times X_2$ projecting onto both spaces. Its distortion is the supremum of $|d_1(x,x')-d_2(y,y')|$ over pairs $(x,y),(x',y')$ in it.
\begin{theorem}\label{main}
Set $L=\max_i\operatorname{length}_i(S)$ and $\delta=\sup_{S\times S}|d_1-d_2|$. There is a correspondence containing the graph of the boundary identification, of distortion at most
\[
                           C L^{14/15}\delta^{1/15}
\]
for an absolute constant $C$. In particular every boundary distance isometry extends uniquely to an isometry of the disks.
\end{theorem}

\begin{theorem}\label{area}
If $d_1\le d_2$ on $S\times S$ then $\area X_1\le\area X_2$, with equality only for an isometry extending the boundary identification. Here area is Hausdorff measure normalised to agree with Euclidean area. In general
\[
       |\area X_1-\area X_2|\le 2L\delta/\pi .
\]
\end{theorem}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.85cm,y=.85cm]
\begin{scope}
\draw[thick] (0,0) ellipse (2.4 and 1.87);
\draw[very thick,Blue,->](-2.4,0)--(2.4,0);
\node[left]at(-2.4,0){$a$};\node[right]at(2.4,0){$b$};
\draw[thick,Teal,->](-1.39,-1.52)--(-.28,1.85);
\draw[thick,Ochre,->](.22,-1.86)--(1.21,1.61);
\draw[Teal](-.455,0)arc(0:71.8:.43);
\draw[Ochre](1.18,0)arc(0:74:.425);
\node[Teal]at(-.28,.34){$\theta$};
\node[Ochre]at(1.45,.32){$\phi$};
\draw[<->,Blue](-.89,-.46)--(.75,-.46);
\node[below,Blue]at(-.075,-.46){$t'-t$};
\node at(0,-2.4){Ordered ends on both arcs};
\end{scope}
\begin{scope}[shift={(6.34,0)}]
\draw[very thick,Blue,->](-2.23,0)--(2.25,0);
\draw[Teal,thick,->](-1.42,-1.16)--(1.1,1.8);
\draw[Ochre,thick,->](.14,-1.16)--(.52,1.8);
\node[dot]at(.41,.99){};
\draw[Blue,<->](-.43,-.53)--(.29,-.53);
\node[Blue,below]at(-.07,-.53){$\Delta t$};
\node[Teal]at(-.99,.43){$\theta$};
\node[Ochre]at(1.22,.43){$\pi-\phi$};
\node at(0,-2.4){$\Delta t\le D h/\min\sin\theta$};
\end{scope}
\begin{scope}[shift={(10.02,-1.39)}]
\draw[->] (0,0)--(3.85,0)node[below]{$t$};
\draw[->] (0,0)--(0,3.02)node[above]{$\theta$};
\fill[Teal!25] (0,1.05)rectangle (3.45,1.83);
\fill[Blue!30] (0,1.05)rectangle (1.77,1.83);
\draw[Teal](0,1.05)--(3.45,1.05)(0,1.83)--(3.45,1.83);
\draw[dashed,Blue] (1.77,0)--(1.77,2.8);
\node[below,Blue]at(1.77,0){$t_0$};
\draw[<->](3.64,1.05)--(3.64,1.83)node[midway,right]{$h$};
\node at(1.7,2.37){$\sin\theta\,dt\,d\theta$};
\node at(1.7,-1.01){Equal mass up to the data error};
\end{scope}
\end{tikzpicture}
\caption{Two crossings in an angle interval of width $h$. If their endpoints fail to be in the same order on both arcs, comparison bounds the separation along the reference chord. Here $D$ bounds the diameter and the minimum is over the interval. Thus the cyclic order and the mass up to $t_0$ almost determine which crossings precede $t_0$.}
\label{pic}
\end{figure}

The classical results of Croke \cite{Croke} and Otal \cite{Otal} and of Croke, Fathi and Feldman \cite{CFF} concern smooth surfaces of nonpositive or negative curvature. Pestov and Uhlmann \cite{PU} proved rigidity for simple Riemannian surfaces. See also Guillarmou and Mazzucchelli \cite{GM} for marked data with trapping and Stefanov \cite{St} for lens data. Ivanov \cite{Iv} proves a two-dimensional minimal filling inequality against general Riemannian competitors. His stability theorem \cite{Is} treats almost minimal fillings of Euclidean domains under additional geometric hypotheses. Our estimate compares two disks under an upper curvature bound alone, with a common perimeter bound setting the scale.

The first part of our proof takes place on smooth strictly convex disks. We use the average angle argument of Otal, in the form developed in \cite[Section 3]{GM}. A single integral against the sine controls the change of angles. We then recover crossing positions by Figure~\ref{pic}. This last step works in flat regions where three geodesics can form a triangle of zero angle defect. The constants permit passage to general disks. For the equality in the area comparison we must also deal with boundary pairs outside the support of the chord measure.

\section{The measure of chords}
For now take smooth Riemannian disks with $K\le0$ and strictly convex smooth boundary. They are $\cat$ by local convexity and Cartan--Hadamard \cite{BH}. Every geodesic runs from boundary to boundary, since it minimises and the disk is compact. Write $\ch$ for the unordered pairs of distinct points in $S$. Two chords cross if their ends alternate. This criterion follows from separation and uniqueness of geodesics.

Let $\lambda_i$ be the measure on $\ch$ obtained by quotienting the Liouville measure of oriented geodesics by reversal, counting each unoriented line once. We specify its normalisation. At a transverse section with arclength $t$ the measure of crossing lines in one orientation is
\begin{equation}\label{flux}
                   d\lambda_i=\sin\theta\,dt\,d\theta,\qquad 0<\theta<\pi ,
\end{equation}
where the angle is from the oriented section to the crossing direction. This is the contraction of area times angular measure by the unit geodesic field. Invariance under the flow gives the same measure at any transverse section. In particular
\begin{equation}\label{crofton}
 \lambda_i(\ch)=\operatorname{length}_i(S),\qquad
 \lambda_i\{\text{chords crossing a segment}\}=2\,\operatorname{length}_i(\text{segment}).
\end{equation}
At the boundary each chord is counted at both ends. Integrating the time in the disk over the two orientations gives $\int_{\ch} d_i(\gamma)\,d\lambda_i(\gamma)=\pi\area X_i$, where $d_i(\gamma)$ is the distance between the ends of $\gamma$.

On a rectangle of pairs from two disjoint boundary arcs, in positively oriented arclength coordinates $u,v$,
\begin{equation}\label{density}
            d\lambda_i=\partial_u\partial_v d_i(u,v)\,du\,dv,\qquad
            0\le\partial_u\partial_v d_i\le 1/d_i(u,v).
\end{equation}
The derivative in $u$ is minus the cosine of the incoming angle by first variation. The initial direction varies monotonically with the other end and its angular speed is at most $1/d_i$. Indeed the transverse Jacobi field for unit initial angular variation has length at least the travelled distance, by the scalar Jacobi equation and $K\le0$. This proves \eqref{density} by \eqref{flux}. In particular the measures of any such rectangle differ by at most $4\delta$, also for adjacent arcs by limits. This holds for an arbitrary boundary homeomorphism.

\subsection*{Tests monotone in the endpoints}
Fix a chord $\gamma=ab$. Parametrise both open arcs between its ends from $a$ towards $b$. The crossing chords form the product of these two arcs. Use coordinates $(t_i,\theta_i)$ as in \eqref{flux}, taking $\gamma$ from $a$ to $b$ and the crossing always in the positive angular sense. Both $t_i$ and $\theta_i$ are monotone in each endpoint separately. For $t_i$ this follows by varying the chords from a fixed point, which are disjoint in the interior. For $\theta_i$ the derivative along $\gamma$ of the distance to that fixed point is $\cos\theta_i$ or $-\cos\theta_i$. The distance is convex.

In the rest of the smooth argument rescale to $L=1$, and use a number $0<\delta<1$ bounding the data error. The diameter is at most one by extension of segments to chords. Write $\crs_\gamma$ for the crossing set.
\begin{lemma}\label{disc}
There is a function $D(\gamma)\ge0$ with $\int D\,d\lambda_i\le C\delta^{1/3}$ for both $i$. On $\crs_\gamma$ the difference of the two integrals of any test in $[0,1]$ with variation at most $10$ on each coordinate line is bounded by $D(\gamma)$, provided the sum of its oscillations on the cells of any $N$ by $N$ rectangular grid is at most $100 N$.
\end{lemma}
\begin{proof}
Set $u=\delta^{2/3}$, $v=\delta^{1/3}$. Divide each arc into $N=\lceil 2/u\rceil$ intervals of equal length in the sum of the two arclength measures. Each has length at most $u$ in either metric. Replace the test by its values at a point in each cell, choosing a product grid of sample points. Along each row, summation by parts and the rectangle discrepancy bound the error between the two step integrals by $44\delta$. For each measure the replacement error on chords of length at least $v$ is bounded by $100Nu^2/v$ by \eqref{density}. Thus we can take
\[
 D(\gamma)=C\delta^{1/3}+\sum_i\lambda_i\{\eta\in\crs_\gamma:d_i(\eta)<v\}.
\]
The integral of the last term for index $i$ against $\lambda_j$ is at most $2(v+\delta)$, by interchanging the chords and using \eqref{crofton} in metric $j$.
\end{proof}

Here are details on the grid hypothesis. A continuous function increasing in both coordinates has sum of cell oscillations at most $2N$ by telescoping the opposite corner differences. Reversing either coordinate gives the other monotonicity choices. The same bound holds for the indicator of a sublevel of such a function on open cells, by taking one-sided limits or by counting the cells met by a monotone frontier. Grid lines have zero measure and we use open cells throughout. Products of a bounded number of these indicators are handled by adding the bounds. We use the lemma for $\sin\theta_i$ (variation at most twice that of $\theta_i$ in the oscillation bound), for an angular interval, and for an angular interval intersected with $t_i<t_0$ and an endpoint rectangle.

\section{The change of angle}
Put
\[
 E(\gamma)=\int_{\crs_\gamma}\sin\theta_1\,(\theta_2-\theta_1)^2\,d\lambda_1 .
\]
Reversing $\gamma$ reverses the other direction too. We choose the orientations of the disks compatibly with the marking of $S$.

\begin{proposition}\label{angles}
We have $\int E\,d\lambda_1\le C\delta^{1/3}$, and the same bound with the indices exchanged.
\end{proposition}
\begin{proof}
Let $\mu$ be area times angular measure on the unit tangent bundle of $X_1$. For $0<x<\pi$ rotate a unit vector $v$ through $x$ at its footpoint. The two resulting oriented chords have corresponding intersecting chords in $X_2$. Denote the positive angle there by $b(v,x)\in(0,\pi)$. Put
\[
                        f(x)=\int(b(v,x)-x)\,d\mu(v).
\]
Starting at the rotated vector and going to $-v$ gives $f(\pi-x)=-f(x)$. For positive $x+y+z=\pi$ we have
\begin{equation}\label{triangle}
                           f(x)+f(y)+f(z)\le0 .
\end{equation}
Indeed take the directions at angles $0,x,x+y$ from $v$. Their images give either three concurrent chords or a triangle. Its interior angles are the three successive gaps measured at the three crossings, taking the last gap up to the reverse of the first line. To see the choice of supplements, the six directions end on the boundary in the order $1,2,3,-1,-2,-3$. At the crossing of 1 and 2 the ends of 3 lie in the two opposite sectors bounded by $2,-1$ and $-2,1$. Thus the two sides going to 3 enclose the other sector angle, from 1 to 2 or from $-1$ to $-2$. The same argument applies cyclically. Comparison gives the sum bound, and rotation preserves $\mu$. This is the angle inequality of \cite[Lemma 3.4]{GM}.

Integrate \eqref{triangle} over the simplex in $dx\,dy$ against $\sin x\sin y\sin z$. Since
\[
 \int_0^{\pi-x}\sin y\sin(x+y)\,dy
             =\tfrac12\big(\sin x+(\pi-x)\cos x\big),
\]
antisymmetry gives $(3\pi/4)\int_0^\pi f(x)\sin x\cos x\,dx\le0$. Disintegrate $\mu$ along oriented chords and use \eqref{flux} for the second line. The two choices of first orientation give the same integral. Hence, writing $\iint_\times$ for integration over ordered crossing pairs,
\begin{equation}\label{first}
 \iint_\times\cos\theta_1\,(\theta_2-\theta_1)\,d\lambda_1^2\le0.
\end{equation}
For $a,b\in[0,\pi]$ Taylor's formula and concavity give
\[
 \sin a+\cos a\,(b-a)-\sin b
 =(b-a)^2\int_0^1(1-s)\sin((1-s)a+sb)\,ds
 \ \ge\ \tfrac13\sin a\,(b-a)^2 .
\]
The integral of $\sin\theta_i$ against $\lambda_i^2$ on crossing pairs is $\pi/4$ times their mass by \eqref{flux}. These masses differ by at most $4\delta$, by changing one factor at a time and applying \eqref{crofton} to the other. With integrand $\sin\theta_2$, which is symmetric under swapping the lines, the same two changes cost at most $C\delta^{1/3}$ by Lemma~\ref{disc}. The Taylor bound and \eqref{first} finish the proof.
\end{proof}

\section{Positions along a chord}
Let $x_i$ be the point a distance $t_0$ from $a$ on $\gamma=ab$, where $0\le t_0\le\min_i d_i(a,b)$.
\begin{proposition}\label{transfer}
For $0<h<1/10$,
\[
 \sup_{q\in S}|d_1(x_1,q)-d_2(x_2,q)|
       \le C\left(\delta+h+\frac{D(\gamma)+\sqrt{E(\gamma)}}h\right).
\]
\end{proposition}
\begin{proof}
Partition $[0,\pi]$ by a translated grid of step $h$. A random uniform translation separates the two angles of a crossing with probability at most $|\theta_1-\theta_2|/h$. We can fix a grid for which the $\lambda_1$-mass $M$ of the separated crossings satisfies
\begin{equation}\label{mm}
 M\le h^{-1}\int_{\crs_\gamma}|\theta_1-\theta_2|\,d\lambda_1
 \le \sqrt{\pi E(\gamma)}/h,
\end{equation}
since $\int_{\crs_\gamma}(\sin\theta_1)^{-1}\,d\lambda_1=\pi d_1(a,b)$.

For an interval $I$ put $B_i=\{\theta_i\in I\}$ and $A_i=B_i\cap\{t_i<t_0\}$ on $\crs_\gamma$. The masses $\lambda_i(A_i)$ agree, both being $t_0\int_I\sin\theta\,d\theta$. Thus
\begin{equation}\label{aa}
                |\lambda_1(A_1)-\lambda_1(A_2)|\le D(\gamma).
\end{equation}
Suppose first that $I$ stays at least $h$ from $0,\pi$, and let $s=\min_I\sin\theta$. Two crossings in $B_i$ with positions more than $h/s$ apart occur in that same order at both boundary arcs. Indeed, disjoint chords have this property by separation. If they meet to one side of $\gamma$, the base angles of their triangle are $\theta,\pi-\phi$ or their simultaneous supplements, where $\theta,\phi\in I$. The comparison angles dominate them. Thus the comparison apex angle is at most $h$ and each comparison base angle has sine at least $s$ since it lies between one base angle and the supplement of the other. The Euclidean sine rule bounds the base by $h/s$. This includes intersections on the boundary.

Remove from $B_1\cap B_2$ both strips $|t_i-t_0|\le h/s$. Each costs at most $Ch^2+D(\gamma)$ in $\lambda_1$ by \eqref{flux} and Lemma~\ref{disc}, since $\max_I\sin\theta\le C s$. On the remaining set the two initial portions are nested. Otherwise a crossing in each of the two opposing differences would have to precede the other on both boundary arcs, in opposite orders for the two metrics. This proves
\[
 \min\{\lambda_1(A_1\setminus A_2),\lambda_1(A_2\setminus A_1)\}
 \le \lambda_1(B_1\triangle B_2)+Ch^2+2D(\gamma).
\]
For intervals within $h$ of an end the same bound follows from the full mass of the interval, by \eqref{flux}. Together with \eqref{aa} and $\sum_I\lambda_1(B_1\triangle B_2)=2M$, this bounds $\sum_I\lambda_1(A_1\triangle A_2)$ by $C(M+h+D(\gamma)/h)$.

A chord separates $x_i$ and $q$ precisely when it separates one of the pairs $(a,q),(a,x_i)$ and leaves the other together, up to a null set. Thus \eqref{crofton} gives
\[
 d_i(x_i,q)=d_i(a,q)+t_0-\sum_I\lambda_i(A_i\cap Q),
\]
where $Q$ is the endpoint condition of separating $a$ and $q$. On $\crs_\gamma$ it is a rectangle, possibly empty or full. Change the sets first under $\lambda_1$, then the measure by Lemma~\ref{disc} once per interval. Now apply \eqref{mm}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} for smooth strictly convex disks]
Call a chord good when $D\le h^2$ and $E\le h^4$. Their complement has $\lambda_1$-mass at most $C\delta^{1/3}/h^4$. Take $h=A\delta^{1/15}$ with $A$ a sufficiently large absolute constant so this mass is less than $h$. When $h\ge1/10$ the diameter bound suffices.

Any point at depth at least $2h$ lies within $h$ of a good chord. Indeed a segment of length $h$ through it meets a family of mass $2h$. Match the nearby position on that chord at equal distance from its first end, clipping to the shorter length at cost at most $\delta$. Proposition~\ref{transfer} matches its distance function on $S$ within $Ch$. Match shallower points via the nearest boundary point. The argument with the indices reversed gives the other inclusion.

The map $x\mapsto d_i(x,\cdot)|_S$ into $C(S)$ with the supremum norm is isometric by prolonging a segment to the boundary. Pair all points whose functions differ by at most $Ch$, including the given boundary pairs. The distortion is at most $2Ch$. Passing to a decreasing error bound handles zero error, by compactness. Rescaling proves the estimate.
\end{proof}
\section{Approximation with a marked boundary}
\begin{proposition}\label{approx}
Every $\cat$ disk with rectifiable boundary is the limit of smooth strictly convex disks of curvature $K\le0$ by correspondences of distortion tending to zero which contain boundary homeomorphisms. The lengths of all marked boundary arcs converge uniformly, and the areas converge.
\end{proposition}
\begin{proof}
We give the details at the boundary. The interior approximation uses the triangulation and comparison construction of \cite{CR,CHRT}.

\smallskip\noindent\emph{Polygonal disks.}
Parametrise the circle by arclength and replace the arcs of a partition of mesh tending to zero by geodesics at constant speed. The walks converge uniformly to the circle. Each is a walk in a finite embedded graph, since two compact segments meet in a segment, a point or the empty set. In a fixed topological disk chart the walk has winding number one about a fixed interior point for large indices.

We can take a simple cycle in the walk, preserving this winding and uniform approximation. Indeed repeated points have parameters at circular distance $o(1)$ uniformly, by injectivity of the limit. Split at a repeated vertex and delete the loop on the short parameter arc. Its image has diameter $o(1)$ and is close to the boundary, hence has winding zero. Keep the retained edges on their original parameter intervals, pausing on deleted gaps. At each repetition we can take both parameter values on retained edges, so the same short-arc bound applies throughout. Each maximal pause has original coincident endpoints and hence is short, since a gap of length approaching the whole circle would leave a walk of winding zero. This procedure terminates since each deletion removes an edge. Replacing the pauses by a strictly increasing reparametrisation arbitrarily close to the nondecreasing one gives the asserted uniform boundary marking. Length is at most the original perimeter. Lower semicontinuity on complementary arcs gives convergence of every arc length, uniform by monotonicity and continuity of the limiting cumulative length.

Write $P_j$ for the closed Jordan disks so obtained. They eventually contain each compact subset of the interior by winding. They are rectifiably connected and their intrinsic distances induce the same topology. Near a boundary point join to it by an ambient segment up to its first contact with the polygon, then follow a short boundary arc. Interior points have ambient balls inside the polygon. Thus the theorem of Lytchak and Stadler \cite[Theorem 1]{LS} applies to each closed disk with vanishing first homology. With the intrinsic metric it is $\cat$.

For fixed interior points $p,q$, we claim that the intrinsic distances in $P_j$ converge to $d_X(p,q)$. Choose finitely many consecutive closed arcs partitioning $\partial X$ such that the sum of arc lengths minus the sum of endpoint distances is less than $\epsilon$. Each subarc has excess at most that of its whole arc by the triangle inequality. Along $[p,q]$ take the first boundary contact and skip to the last contact with the same partition arc. Replace this piece by the subarc between the two contacts. Continue from this last time with unused arcs, always taking the earliest remaining contact, including at the current time, then the last on its arc. Each step uses up one arc and none can recur strictly later. This gives a finite chain of length at most $d_X(p,q)+\epsilon$ made of boundary arcs and gaps with open interiors in $\operatorname{int} X$.

To realise a gap in $P_j$, start at an interior midpoint and go towards each end until the first contact with $\partial P_j$ or a fixed interior end. For a boundary end the contact converges to that end since every compact interior subsegment is eventually inside. The marked parameters converge as well by uniform approximation and injectivity. Join the contact points along the marked polygon, including short connectors at isolated contacts. Arc length convergence proves the claim. The convergence is uniform on $P_j\times P_j$ by compactness. Indeed points tending to an interior point can be joined to it by short segments. Points tending to $z\in\partial X$ are intrinsically close to the marked copy of $z$ by the first-contact argument. The latter points can in turn be joined at arbitrarily small cost to a sufficiently close fixed interior point, by the same argument and uniform control of short arcs. This proves the required convergence by correspondences.

\smallskip\noindent\emph{Comparison triangles.}
A segment ending at an interior point of a $\cat$ disk continues through that point. Otherwise contraction to a point a little way back along the segment by geodesics in a small convex ball would contract the punctured ball off its centre, impossible for a loop winding once about it. Compactness permits continuation up to the boundary.

Apply \cite[Theorem 2.4]{CHRT}, based on \cite{CR}, to a fixed polygonal disk. We have a finite geodesic triangulation of mesh at most $\epsilon$ whose edge graph with its path metric approximates distances there to $\epsilon$. Replace every triangle by the Euclidean comparison triangle, matching lengths along the edges, with subdivisions where required.

We check the cone angles. At an interior vertex on a subdivided side the two opposite edge directions make angle $\pi$, so the sum of the comparison sectors on either side is at least $\pi$ by the triangle inequality for angles. At any other interior vertex $A$, prolong an incident edge backwards. If the opposite ray lies along an edge initially, the same argument works. Otherwise the ray starts inside a face $ABC$ and splits its sector. We claim that the angles $\alpha,\beta$ it makes in the original disk with the two side rays have sum at most the Euclidean comparison angle $\bar A$ of this face.

Indeed endow the closed face with its intrinsic metric, again $\cat$ by \cite{LS}. The sides are still geodesics. Join the two points at distance $t$ down its sides by the intrinsic segment. It has length at most $2t\sin(\bar A/2)<2t$ by comparison. It crosses the splitting ray, for small $t$, since it stays near the vertex and the ray separates the two sides there. More explicitly the ray prolonged to its first boundary hit is a crosscut to $BC$, by uniqueness on $AB,AC$. If the crossing is at radius $s$, the length is at least
\[
 \sqrt{t^2+s^2-2st\cos\alpha}+\sqrt{t^2+s^2-2st\cos\beta}
\]
by angle comparison in the original disk. For $\alpha+\beta\ge\pi$ this convex function of $s\ge0$ is minimised at zero. Otherwise it is at least $2t\sin((\alpha+\beta)/2)$ by the plane triangle inequality. This proves the claim. Adding sectors around each half from the chosen ray to its opposite gives a cone angle of at least $2\pi$.

Thus the polyhedral disk is $\cat$ by the link condition and Cartan--Hadamard. Distances on its edges dominate the old distances by replacing each straight piece across a face by the old segment between the matching points and using comparison. For instance one can do this for polygonal paths approaching the distance. The edge graph bounds the other error by $\epsilon$. Every point is within mesh size of the edges in both disks, and boundary lengths agree. This is the comparison construction of \cite[Section 6]{CHRT}.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.92cm,y=.91cm]
\begin{scope}
\draw[thick](0,0)--(1.28,2.41)--(4.55,.43)--cycle;
\draw[Teal,very thick](0,0)--(2.94,1.4);
\draw[Blue,thick](.8,1.51)to[bend left=6](1.69,.16);
\node[below]at(0,0){$A$};
\node[above]at(1.28,2.41){$B$};
\node[right]at(4.55,.43){$C$};
\node[Teal]at(1.9,1.21){$s$};
\node[Blue]at(1.8,.46){$t$};
\node[Blue]at(.45,1.44){$t$};
\node at(2.15,-.87){A ray splits the face};
\end{scope}
\begin{scope}[shift={(6.17,.26)}]
\draw[Blue,very thick](1.37,1.88)--(0,0)--(2.33,0);
\draw[Teal,thick](0,0)--(2.1,.94);
\draw[thick,dashed](1.37,1.88)--(2.1,.94)--(2.33,0);
\node[dot]at(2.1,.94){};
\node at(.76,.66){$\alpha$};\node at(.97,.19){$\beta$};
\node at(2.41,1.57){$s$};
\node at(1.32,-1.13){Two lower bounds};
\end{scope}
\begin{scope}[shift={(10.45,.15)}]
\draw[thick](0,0)--(1.97,0)--(1.97,1.94);
\fill[Blue!16](0,-.77)rectangle(1.97,0);
\fill[Blue!16](1.97,0)rectangle(2.74,1.94);
\draw[Blue,thick](0,0)--(0,-.77)--(1.97,-.77)--(1.97,0)--(2.74,0)--(2.74,1.94)--(1.97,1.94);
\filldraw[draw=Teal,fill=Teal!16,thick](3.94,.88)--(3.94,.11)arc(-90:90:.77)--cycle;
\node[dot]at(3.94,.88){};\node[dot]at(1.97,0){};
\node at(2.32,-1.02){Strips and half disk};
\end{scope}
\end{tikzpicture}
\caption{In a face, a short segment between the sides meets the splitting ray. Comparison at the vertex bounds the two pieces from below. At right the two free short sides of the rectangles are glued to the two radii on the diameter. The old vertex receives a total additional angle of $2\pi$.}
\end{figure}

\smallskip\noindent\emph{Smoothing.}
On each boundary edge attach a Euclidean rectangle of width $b$. Between consecutive rectangles insert a Euclidean half disk of radius $b$ centred at their common old vertex, with the two halves of its diameter glued to the short sides. At each old vertex this adds $2\pi$ to the interior angle. Retraction collapsing the rectangles normally and the half disks to their centres is short, so all old distances persist. The outer boundary is weakly convex and $C^1$ in a flat collar. For a fixed polygon the extra length tends to zero with $b$. Mark this boundary by arclength, rescaling the total length, to obtain the required approximation.

At a cone of angle $2\pi c$, $c\ge1$, replace the polar metric near its centre by
\[
                      ds^2+f(s)^2d\phi^2,\qquad \phi\bmod 2\pi ,
\]
where $f(0)=0$ and $f'$ increases smoothly from a constant $1$ near zero to a constant $c$. Then $K=-f''/f\le0$ and the exterior is the old cone after a translation of radius. The changed disks can be taken disjoint and arbitrarily small. Changing a path from its first to last visit to such a disk costs at most the new diameter. In either direction the sum of the finitely many diameter bounds tends to zero.

Smooth the line-circle joins in flat charts as convex graphs, by convolution near the join with a symmetric mollifier. On the straight part convolution is unchanged and on the circular part cut back to the original graph inside an interval of strictly positive curvature, using $C^2$ convergence there. These $C^1$-small changes extend to diffeomorphisms of collars with distortion tending to zero. Finally solve $\Delta u=1$, $u|_{\partial}=0$, with $\Delta=\operatorname{div}\nabla$. The outward derivative is positive by the boundary point lemma. Multiplication of the metric by $e^{2\tau u}$ for small $\tau>0$ makes the boundary strictly convex, since its curvature becomes $k+\tau\partial_\nu u$, and the new curvature is $e^{-2\tau u}(K-\tau)$. Taking successively fine approximations gives the stated distance and length convergence.

\smallskip\noindent\emph{Area.}
In the interiors we use Lytchak and Nagano \cite[Definition 5.12 and Theorem 12.1]{LN}. Their local convergence of canonical measures applies on small balls whose concentric closed tenfold balls stay in the interior. Indeed the interiors are locally geodesically complete by the continuation argument above. The balls and their tenfold enlargements converge by geodesicity and the correspondences, and fixed-scale packing is uniformly bounded by compact convergence. These are pure two-dimensional spaces, so the canonical measure is Hausdorff area. This gives local weak convergence away from the boundary, for example after isometric embeddings in a common compact metric space.

To exclude loss in the collar cover the $r$-neighbourhood of the boundary of each smooth disk by at most $1+C/r$ balls of radius $2r$ centred on it. The area of each is bounded by $Cr$ times the chord measure of lines meeting it, by integration of time and the diameter bound on each intersection. These chord measures tend uniformly to zero as $r\to0$ and the index tends to infinity. In fact from a boundary point at distance at least $\sqrt r$ from the centre, directions reaching the ball lie in an angle of size at most $C\sqrt r$ by triangle comparison. The remaining boundary points have total arclength tending uniformly to zero, by the uniform convergence of the marked distances to a metric on the circle and convergence of arc lengths. Now apply the boundary flux formula. Thus the collar areas tend uniformly to zero in this limit. The limiting boundary has zero area by rectifiability, proving area convergence.
\end{proof}
\section{Rigidity and order}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Approximate both disks by Proposition~\ref{approx} with the same boundary labels. Compose the smooth correspondences with the approximation correspondences. Distortions add and the boundary pairs are retained. A subsequential Hausdorff limit of the closures in $X_1\times X_2$ gives the asserted bound. The distance function embeddings into $C(S)$ remain isometric by the same approximation. Thus a zero-distortion correspondence gives the unique possible extension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{area}]
On the compact space of unordered pairs including the diagonal, pass to weak limits $\lambda_i$ of the smooth chord measures. Discard any diagonal part. Write $ds_i$ for the arclength measures in the common marking. The off-diagonal bounds and identities \eqref{density} pass to the limit. Indeed on compact rectangles off the diagonal the distances converge uniformly and are bounded away from zero. The measures there are dominated in the limit by $ds_i(u)\,ds_i(v)/d_i(u,v)$, by testing first against continuous functions. Thus rectangle edges have zero mass. Passing the four-corner identity proves the mixed derivative formula in the sense of distributions in the common arclength parameter $s$ for $ds_1+ds_2$.

For the approximations \eqref{crofton} and symmetry of crossing give
\[
                 \int d_1\,d\lambda_2=\int d_2\,d\lambda_1 .
\]
This identity passes directly to the limit since the distances vanish on the diagonal. So does the area formula by Proposition~\ref{approx}. Subtraction yields
\begin{equation}\label{diff}
        \pi(\area X_2-\area X_1)=\int_{\ch}(d_2-d_1)\,d(\lambda_1+\lambda_2).
\end{equation}
This proves both inequalities.

Suppose $f=d_2-d_1\ge0$ and the right hand side vanishes. On any open rectangle off the diagonal, $f$ is Lipschitz in the common coordinates $u,v$ and its mixed derivative $f_{uv}$ is locally bounded. On the open set $f>0$ both measures vanish. On $f=0$ we have $f_u=0$ almost everywhere by absolute continuity on horizontal lines. For almost every $u$, the function $f_u(u,\cdot)$ has a locally absolutely continuous representative with derivative $f_{uv}$ by the distributional identity and Fubini. Applying the same level set fact vertically gives $f_{uv}=0$ almost everywhere on $f=0$ too.

Consequently $f_u(u,v)=g(u)$ almost everywhere off the diagonal, since the circle minus $u$ is connected. Symmetry gives $f_v(u,v)=g(v)$. On a short parameter interval let $G$ be a primitive of $g$. Then on the triangle $u<v$ we have $f=G(u)+G(v)+c$. The diagonal values force $G$ to be constant. Thus $f$ is constant off the diagonal and vanishes by continuity. Apply Theorem~\ref{main}.
\end{proof}

\subsection*{A metric that loses rank at the boundary}
Consider a Riemannian open disk with a smooth compactification to a closed disk, having in an inward collar the form
\[
                   r^k a(r,y)\,dr^2+H(r,y)\,dy^2 ,
 \qquad k>0,\quad a,H>0,\quad H_r(0,y)<0,
\]
with smooth coefficients up to $r=0$. Assume $K\le0$ throughout the interior. The completion is a $\cat$ disk with rectifiable boundary. Indeed $\rho=r^{1+k/2}$ gives a continuous positive metric in the closed collar. The truncated disks $r\ge\epsilon$ have strictly convex boundary by the sign of $H_r$ and hence are $\cat$. They converge to the completion since pushing the collar up to $\rho=\epsilon^{1+k/2}$ increases lengths by a factor at most $1+o(1)$ by continuity. The conclusion follows by triangle comparison in the limit.

This includes the two-dimensional kinetic metrics with a simple zero of the transverse coefficient. Boundary travel distances alone determine the completed length space. The conclusion is intrinsic and requires neither an analytic continuation nor identification of incidence angles at a singular boundary. If travel times are used they must measure the lengths of minimising paths in the prescribed metric. An electromagnetic interpretation would require a propagation model.

\begin{question}
Does an estimate with a universal positive exponent hold in each dimension $n\ge3$ for compact nonpositively curved Riemannian balls with strictly convex boundary, diameter and boundary volume at most one?
\end{question}

\end{document}